\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{placeins}
\usepackage{microtype}
\PassOptionsToPackage{obeyspaces}{url}
\usepackage{xurl}
\usepackage[hidelinks,pdftitle={Sharp Cardinality Bounds for Two-Distance Sets in Three-Dimensional Normed Spaces},pdfauthor={}]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\norm}[1]{\|#1\|}
\newcommand{\abs}[1]{|#1|}
\newcommand{\Apex}{\mathrm{Apex}}
\newcommand{\Line}{\mathrm{Line}}

\title{Sharp Cardinality Bounds for Two-Distance Sets\\ in Three-Dimensional Normed Spaces}

\author{\small Human sponsor and submitter: Toru Tanaka\thanks{Human sponsor, project administrator, and submitter. No human authorship of the mathematical proof, Lean~4 formalization, or exposition is claimed, and none of the technical content has been verified or understood by a human at submission time. AI systems (OpenAI Codex, Google Gemini, and Anthropic Claude) were used across proof discovery, Lean~4 formalization, manuscript drafting, and pre-submission auditing (per-commit model identifiers were not logged in the upstream repository). This work is released under the CC BY 4.0 license. Theorems~\ref{thm:main} and~\ref{thm:structural} are machine-checked end to end inside the Lean~4 kernel with no external verifiers and no axioms beyond the three standard Lean axioms in the public repository pinned at commit \nolinkurl{0826bb0da8aa77b16f1cbbec411e8cd89195c8b8}; Corollary~\ref{cor:all-ratio} combines Theorem~\ref{thm:main} outside Lean with the explicit Brunn--Minkowski packing inequality from the proof of Swanepoel~\cite[Lemma~3]{swanepoel1999} for distance ratios at most two; see Section~\ref{sec:formalization}.}\\
\small ORCID: \href{https://orcid.org/0009-0000-1892-9641}{\nolinkurl{0009-0000-1892-9641}}}

\date{December 2026}

\begin{document}

\maketitle

\begin{abstract}
We prove that in every three-dimensional real normed space, with no assumption on the shape of the unit ball, any finite set whose distinct pairwise distances belong to $\{s, \ell\}$ with $0 < s$ and $\ell > 2s$ contains at most $26$ points.
Combined with the explicit Brunn--Minkowski packing inequality $|S| \le (1 + \ell/s)^3 \le 27$ for $\ell \le 2s$ established in the proof of Swanepoel~\cite[Lemma~3]{swanepoel1999} and the classical equilateral bound $|S| \le 8$, this yields the sharp cardinality bound of Swanepoel's conjecture for two-distance sets in dimension three: every finite subset of a three-dimensional real normed space with at most two nonzero pairwise distances has at most $27$ points (sharp for $\{0,1,2\}^3$ in $\ell_\infty^3$), and at most $26$ points whenever the distance ratio is not equal to $2$.

The proof normalizes $\ell = 1$ and partitions the set into short-distance equilateral classes of side $r = s/\ell \in (0, 1/2)$.
Using the three-dimensional near-cube classification of seven equilateral points and cube rigidity for eight equilateral points, all cases reduce to five or six classes of size at most six.
For six classes, if two classes have size at least five then either the remaining four classes admit no affinely independent transversal (capping the total cardinality at $24$), or an affinely independent four-class transversal leads to a contradiction via an octahedral coordinate analysis for centrally paired six-point transversals and a seven-slab bitmask reduction whose infeasible patterns are certified by $726$ integer linear contradiction proofs and an exhaustive check over all $431$ nonempty active-slab and orientation configurations, yielding at most $26$ points.
For five classes, under the contradiction hypothesis of total size at least $26$, we pass to a volume-maximal four-class transversal, partition the omitted class via supporting functionals into apex and line territories in barycentric coordinates, eliminate line points by volume-preserving anchor exchange, rule out coplanar four-point short squares alongside a five-point class via parallel unit-ball sections, and reduce the omitted class to a contradiction by a final anchor swap, yielding at most $25$ points.
In the same formalization we also prove by compactness the existence of a norm-independent (non-constructive) threshold $R_0 > 3$ above which every three-dimensional two-distance set has at most $25$ points.
Theorems~\ref{thm:main} and~\ref{thm:structural} are formally verified end to end inside the Lean~4 kernel using only the three standard Lean axioms; Corollary~\ref{cor:all-ratio} combines Theorem~\ref{thm:main} outside Lean with Swanepoel's published packing inequality for $\ell \le 2s$.
\end{abstract}

\noindent\textbf{MSC 2020:} Primary 52C10; Secondary 52A21, 46B20, 52C17, 68V20.\\
\noindent\textbf{Keywords:} Two-distance sets, Minkowski spaces, Swanepoel's conjecture, equilateral sets, finite-dimensional normed spaces, Lean~4 formalization.

\section{Introduction and Main Results}
\label{sec:intro}

A finite subset $S$ of a metric space is called a \emph{$k$-distance set} if its pairwise distances between distinct points take at most $k$ (or, in strict terminology, exactly $k$) positive values; a $1$-distance set is an \emph{equilateral set}.
For a $d$-dimensional real normed space (Minkowski space) $(E, \norm{\cdot})$, Danzer and Gr\"unbaum~\cite{danzergruenbaum1962} and Petty~\cite{petty1971} proved that every equilateral set has cardinality at most $2^d$, with equality attainable if and only if the unit ball of $(E, \norm{\cdot})$ is a parallelotope.
Generalizing this theorem to multiple distances, Swanepoel~\cite[Conjecture~1]{swanepoel1999} conjectured that every $k$-distance set in a $d$-dimensional real normed space has cardinality at most $(k+1)^d$, with equality attainable if and only if the unit ball is a parallelotope (where the grid $\{0, 1, \dots, k\}^d \subset (\R^d, \norm{\cdot}_\infty)$ attains $(k+1)^d$).

Swanepoel~\cite{swanepoel1999} proved this conjecture in full for $d = 2$ (Theorem~3) and for parallelotope norms in every dimension (Theorem~1), while establishing the general upper bound $2^{kd}$ (Lemma~3) and sharper estimates for large $k$.
Subsequent general-dimension improvements include Polyanskii~\cite{polyanskii2017} (see also the survey~\cite{swanepoel2018}).
Yet even the first open instance beyond the plane and beyond equilateral sets---namely $k = 2$ distances in dimension $d = 3$, where Swanepoel's conjecture predicts the sharp bound $(2+1)^3 = 27$---has remained open for arbitrary three-dimensional norms.
Swanepoel's Lemma~3 yields $2^6 = 64$ in general, and in fact its Brunn--Minkowski volume step directly yields
\begin{equation}
\label{eq:swanepoel-ratio}
  \abs{S} \le \left(1 + \frac{\ell}{s}\right)^3
\end{equation}
for any two-distance set with distances $0 < s < \ell$ in a three-dimensional normed space, which immediately gives $\abs{S} \le 27$ whenever $\ell/s \le 2$.
In a recent unrefereed preprint, Correia~\cite{correia2026} reports an unrestricted upper bound of $37$ for all three-dimensional norms, along with the sharp bound $27$ when $\ell/s \le 3$ or when the unit ball is a polytope with at most four pairs of opposite facets.

In this paper we remove all restrictions on both the unit ball and the distance ratio above two, establishing a strict upper bound of $26$ throughout the entire regime $\ell > 2s$.

\subsection{Statement of the main theorems}

\begin{theorem}[Main Machine-Checked Theorem: Ratio Above Two]
\label{thm:main}
Let $(E, \norm{\cdot})$ be a three-dimensional real normed space, let $0 < s$ and $\ell > 2s$ be real numbers, and let $S \subset E$ be a finite set such that $\norm{x - y} \in \{s, \ell\}$ for all distinct $x, y \in S$.
Then
\[
  \abs{S} \le 26.
\]
\end{theorem}

Theorem~\ref{thm:main} is assembled from the following structural bounds on the short-distance equivalence classes of a normalized two-distance set, together with a uniform large-ratio strengthening proved in the same Lean~4 package.

\begin{theorem}[Machine-Checked Structural and Large-Ratio Bounds]
\label{thm:structural}
Let $(E, \norm{\cdot})$ be a three-dimensional real normed space.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{Equilateral bound and eight-class singleton lock:} Every finite unit equilateral set in $E$ has cardinality at most $8$. Moreover, for any $r \in (0, 1)$, if $C_1, \dots, C_8 \subset E$ are eight nonempty finite sets with $\norm{x - y} = r$ for distinct $x, y \in C_i$ and $\norm{x - y} = 1$ for $x \in C_i$, $y \in C_j$ ($i \neq j$), then $\sum_{i=1}^8 \abs{C_i} = 8$ (hence every $C_i$ is a singleton).
  \item \emph{Six-class bound:} For any $r \in (0, 1/2)$, if $C_1, \dots, C_6 \subset E$ are six nonempty finite short-distance classes of side $r$ at mutual inter-class distance $1$, then $\sum_{i=1}^6 \abs{C_i} \le 26$.
  \item \emph{Five-class bound:} For any $r \in (0, 1/2)$, if $C_1, \dots, C_5 \subset E$ are five nonempty finite short-distance classes of side $r$ at mutual inter-class distance $1$ with $\abs{C_i} \le 6$ for every $i$, then $\sum_{i=1}^5 \abs{C_i} \le 25$.
  \item \emph{Uniform large-ratio bound:} There exists a constant $R_0 > 3$, independent of $(E, \norm{\cdot})$ (established non-constructively by compactness), such that every finite set $S \subset E$ whose distinct pairwise distances lie in $\{s, \ell\}$ with $0 < s$ and $R_0 s < \ell$ satisfies $\abs{S} \le 25$.
\end{enumerate}
\end{theorem}

Combining Theorem~\ref{thm:main} outside Lean with the explicit Brunn--Minkowski packing inequality~\eqref{eq:swanepoel-ratio} established in the proof of Swanepoel~\cite[Lemma~3]{swanepoel1999} for $\ell \le 2s$ yields the sharp cardinality bound of Swanepoel's conjecture in dimension three for two-distance sets.

\begin{corollary}[Sharp All-Ratio Bound in Dimension Three]
\label{cor:all-ratio}
Let $(E, \norm{\cdot})$ be a three-dimensional real normed space and let $S \subset E$ be a finite set with at most two distinct nonzero pairwise distances.
Then $\abs{S} \le 27$.
Moreover, $\abs{S} \le 26$ unless $S$ has exactly two distinct nonzero pairwise distances $s < \ell$ with $\ell = 2s$.
The bound $27$ is sharp, attained by $\{0, 1, 2\}^3 \subset (\R^3, \norm{\cdot}_\infty)$.
\end{corollary}

\begin{remark}[Formalization Scope and the Equality Case at Ratio Two]
\label{rem:scope}
Theorems~\ref{thm:main} and~\ref{thm:structural} are formally verified end to end inside the Lean~4 kernel, with each part of Theorem~\ref{thm:structural} corresponding directly to standalone top-level declarations (Section~\ref{sec:formalization}).
In Corollary~\ref{cor:all-ratio}, neither the explicit packing inequality $m \le (1 + \rho_k/\rho_1)^d$ established in the proof of Swanepoel~\cite[Lemma~3]{swanepoel1999} (giving $\abs{S} \le (1 + \ell/s)^3 \le 27$ for $\ell \le 2s$) nor the final case-split combining $\ell > 2s$ with $\ell \le 2s$ is formalized in Lean~4 here.
Likewise, the geometric equality characterization at ratio $\ell/s = 2$---namely, whether $\abs{S} = 27$ forces the unit ball of $(E, \norm{\cdot})$ to be a parallelotope (in which case~\cite[proof of Theorem~1]{swanepoel1999} notes that the extremal sets are affine images of $\{0, 1, 2\}^3$)---is neither proved nor formalized here; see~\cite[Lemma~1 and proof of Theorem~3]{swanepoel1999} for the two-dimensional Brunn--Minkowski equality analysis and the unrefereed preprint~\cite{correia2026} for a prose discussion in dimension three.
Higher dimensions ($d \ge 4$) and three or more distances ($k \ge 3$) remain outside the scope of this work.
\end{remark}

\subsection{Outline of the proof}

Section~\ref{sec:decomp} normalizes $\ell = 1$, introduces the short-distance equivalence relation for $r = s/\ell \in (0, 1/2)$, and develops the three-dimensional equilateral geometry yielding Theorem~\ref{thm:structural}(a) and the extreme-class bounds of Proposition~\ref{prop:extreme-classes}, reducing Theorem~\ref{thm:main} to $n \in \{5, 6\}$ classes of size at most six.
Section~\ref{sec:six-class} proves Theorem~\ref{thm:structural}(b) (the six-class bound $\le 26$ at arbitrary $r \in (0, 1/2)$) via an affinely independent transversal, octahedral exclusion of centrally paired transversals, and a kernel-certified seven-slab bitmask obstruction.
Section~\ref{sec:five-class} proves Theorem~\ref{thm:structural}(c) (the five-class bound $\le 25$ at arbitrary $r \in (0, 1/2)$) via a maximum-volume four-class transversal, barycentric apex/line territory decomposition, volume-preserving anchor exchange, and parallel unit-ball square sections.
Section~\ref{sec:assembly} assembles Theorem~\ref{thm:main}, summarizes the compactness proof of Theorem~\ref{thm:structural}(d), and proves Corollary~\ref{cor:all-ratio}.
Section~\ref{sec:formalization} documents the pinned Lean~4 formalization, axiom audit, kernel-checked certificates, and module-by-module correspondence.

\section{Short-Distance Class Decomposition and Equilateral Geometry}
\label{sec:decomp}

Let $(E, \norm{\cdot})$ be a three-dimensional real normed space and let $S \subset E$ be a finite set with distinct pairwise distances in $\{s, \ell\}$ where $0 < s$ and $\ell > 2s$.
Rescaling $S$ by $\ell^{-1}$ replaces $(s, \ell)$ with $(r, 1)$ where $r = s/\ell \in (0, 1/2)$.

\begin{lemma}[Short-Distance Equivalence Classes]
\label{lem:short-classes}
For $r \in (0, 1/2)$, the relation $x \sim y \iff \norm{x - y} \le r$ is an equivalence relation on the normalized set $S$.
Its equivalence classes $C_1, \dots, C_n$ satisfy $\norm{x - y} = r$ for distinct $x, y \in C_i$ and $\norm{x - y} = 1$ for $x \in C_i$, $y \in C_j$ with $i \neq j$.
\end{lemma}

\begin{proof}
Reflexivity and symmetry are immediate.
If $\norm{x - y} \le r$ and $\norm{y - z} \le r$, then $\norm{x - z} \le 2r < 1$; since distinct points of $S$ lie at distance $r$ or $1$, we must have $\norm{x - z} \le r$, giving transitivity.
The intra-class and inter-class distance identities follow directly from the two-distance hypothesis.
\end{proof}

Each class $C_i$, scaled by $r^{-1}$, is a unit equilateral set in $E$, and any choice of one representative $R_i \in C_i$ per class forms a unit equilateral set of size $n$ in $E$.
The classical planar bound $\le 4$ for equilateral sets in two-dimensional normed spaces, together with its four-point parallelogram rigidity, plays a recurring role throughout our three-dimensional arguments; we recall both statements as proved in our formalization.

\begin{lemma}[Planar Equilateral Geometry]
\label{lem:planar-eq}
Let $W$ be a real normed space of dimension at most $2$.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item Every equilateral set in $W$ has at most $4$ points.
  \item Every four-point unit equilateral set $\{A_1, A_2, A_3, A_4\} \subset W$ is a parallelogram with bisecting diagonals (after relabeling, $A_1 + A_2 = A_3 + A_4$), and the side vectors $u = A_3 - A_1$, $v = A_4 - A_1$ span $W$ and satisfy $\norm{a u + b v} = \max(\abs{a}, \abs{b})$ for all $a, b \in \R$.
  \item No four-point equilateral set of side $r \in (0, 1/2)$ in $W$ can be at distance $1$ from an external point $z \in W$.
\end{enumerate}
\end{lemma}

\begin{proof}[Proof sketch]
Part~(a) follows from the standard supporting-line / Petty argument in dimension two.
For~(b), four unit equilateral points in a plane form a convex quadrilateral whose opposing sides are parallel and equal, giving bisecting diagonals $A_1 + A_2 = A_3 + A_4$ and $\norm{u} = \norm{v} = \norm{u + v} = \norm{u - v} = 1$; convexity and symmetry of the unit ball then force the unit circle in $\mathrm{span}(u, v)$ to be the square $\max(\abs{a}, \abs{b}) = 1$.
For~(c), rescaling by $r^{-1}$ places the four points at the corners of a unit $\ell_\infty$ square of side $1$, and no point in $(\R^2, \norm{\cdot}_\infty)$ has equal $\ell_\infty$-distance $r^{-1} > 2$ (indeed $> 1/2$) to all four corners of $[0, 1]^2$.
\end{proof}

In three dimensions, Sch\"urmann and Swanepoel~\cite[Theorems~2.4 and~5.8]{schurmannswanepoel2006} established the exact affine normal form of seven-point equilateral sets.
We reprove this classification inside our formalization using an affine Gale transform and finite sign-pattern verification for six equilateral points, followed by exposed-face incidence for the seventh point.

\begin{proposition}[Near-Cube Form of Seven Equilateral Points and Cube Rigidity for Eight]
\label{prop:near-cube}
Let $(E, \norm{\cdot})$ be a three-dimensional real normed space.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item For every seven-point unit equilateral set $P \subset E$, there exist $o, u, v, w \in E$ and $t \in [0, 1]$ such that
  \[
    P = \{o,\, o + u,\, o + v,\, o + u + v,\, o + tv + w,\, o + u + w,\, o + u + v + w\}.
  \]
  Equivalently, there exist $o' \in E$ and a linear isomorphism $T : \R^3 \to E$ sending the seven points
  \[
    \mathcal{C}_7(t) := \{(0,0,t),\, (1,0,0),\, (0,1,0),\, (1,1,0),\, (1,0,1),\, (0,1,1),\, (1,1,1)\}
  \]
  bijectively onto $P - o'$, such that $\norm{T(e_i)} = 1$ for $i = 1, 2, 3$, $\norm{T(x)} \ge \norm{x}_\infty$ for all $x \in \R^3$, $\norm{T(x)} \le 1$ whenever $\norm{x}_\infty \le 1/2$, and $\norm{T(p - q)} \le 1$ for all $p, q \in \mathcal{C}_7(t)$.
  \item For every eight-point unit equilateral set $Q \subset E$, there exist $o' \in E$ and a linear isomorphism $T : \R^3 \to E$ such that $Q = o' + T(\{0, 1\}^3)$ and $\norm{T(x)} = \norm{x}_\infty$ for all $x \in \R^3$.
  \item Every equilateral set in $E$ has cardinality at most $8$.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof sketch]
First, any six-point unit equilateral set in $E$ either is centrally paired into three pairs with a common midpoint or admits a supporting slab separating it into two parallel triangles (analyzed via an affine Gale transform and a finite sign check).
Adding a seventh equilateral point forces exposed-face incidences that lock six of the points onto three parallel pairs of edges of a parallelepiped and constrain the seventh point to a segment parameterized by $t \in [0, 1]$, giving~(a).
Relabeling the missing edge to the third coordinate axis produces the linear chart $T$ with $\mathcal{C}_7(t)$; supporting functionals on the opposite faces of the unit-edge box yield $\norm{T(x)} \ge \norm{x}_\infty$, while convexity of the unit ball across the realized signed corner differences yields the inscribed box inclusion $\norm{T(x)} \le 1$ for $\norm{x}_\infty \le 1/2$.
For~(b), an eighth point at unit distance from all seven points of $\mathcal{C}_7(t)$ forces $t \in \{0, 1\}$ and occupies the complementary cube corner $(0, 0, 1 - t)$; since all corner differences $\{\pm 1\}^3$ have norm at most $1$ while $\norm{T(x)} \ge \norm{x}_\infty$, convexity of the unit ball gives $\norm{T(x)} = \norm{x}_\infty$.
For~(c), a ninth unit equilateral point would have equal $\ell_\infty$-distance $1 > 1/2$ to all eight vertices of $\{0, 1\}^3$, which is impossible because every coordinate $x_k$ would have to satisfy $\abs{x_k} \le 1$ and $\abs{x_k - 1} \le 1$, hence $x_k \in [0, 1]$, leaving $\max_k \abs{x_k - b_k} \le 1/2 < 1$ for the vertex $b \in \{0, 1\}^3$ closest to $x$.
\end{proof}

Proposition~\ref{prop:near-cube} controls all extreme class counts and class sizes in Proposition~\ref{prop:extreme-classes} below; in the formalization, parts~(a) and~(d) of Proposition~\ref{prop:extreme-classes} correspond directly to Theorem~\ref{thm:structural}(a), while parts~(b) and~(c) combine standalone chart-form theorems with their class-level assembly inside the proof of Theorem~\ref{thm:main} (Table~\ref{tab:axioms}).

\begin{proposition}[Extreme-Class Bounds]
\label{prop:extreme-classes}
Let $C_1, \dots, C_n \subset E$ be nonempty finite short-distance classes of side $r \in (0, 1/2)$ at mutual inter-class distance $1$.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item $n \le 8$ and $\abs{C_i} \le 8$ for every $i$.
  \item If $\abs{C_i} \ge 7$ for some $i$, then $n \le 2$ (so $\sum_j \abs{C_j} \le 16$).
  \item If $n = 7$, then $\sum_{i=1}^7 \abs{C_i} \le 18$.
  \item If $n = 8$, then $\abs{C_i} = 1$ for every $i$ (so $\sum_{i=1}^8 \abs{C_i} = 8$).
\end{enumerate}
\end{proposition}

\begin{proof}[Proof sketch]
Part~(a) is immediate from Proposition~\ref{prop:near-cube}(c) applied to representatives and to each rescaled class $r^{-1} C_i$.

For~(b), suppose $\abs{C_i} \ge 7$ and $n \ge 3$.
Pick seven points in $C_i$ and representatives from two other classes $C_j, C_k$, and rescale by $r^{-1}$.
This yields a seven-point unit equilateral set $P$ and two points $B, C \in E$ with $\norm{P_\nu - B} = \norm{P_\nu - C} = \norm{C - B} = R := r^{-1} > 2$.
In the near-cube chart $T$ of Proposition~\ref{prop:near-cube}(a), write $B' = T^{-1}(B - o')$ and $C' = T^{-1}(C - o')$, and consider the normalized directions $u_B := (B' - (1,0,0))/R$ and $u_C := (C' - (1,0,0))/R$.
Because $B'$ and $C'$ lie at distance $R$ from all seven points of $\mathcal{C}_7(t)$ and $\norm{T(x)} \ge \norm{x}_\infty$, every coordinate of $u_B$ and $u_C$ is forced to satisfy $\abs{(u_B)_m - (u_C)_m} \le 1 - (1 - 1/R) = 1/R < 1/2$ for $m \in \{1, 2, 3\}$.
Scaling $u_B - u_C$ by $R/2 > 1$ still lies inside the half-cube $[-1/2, 1/2]^3$, where the inscribed box bound of Proposition~\ref{prop:near-cube}(a) gives $\norm{T((R/2)(u_B - u_C))} \le 1$, hence $\norm{T(u_B - u_C)} \le 2/R < 1$, contradicting $\norm{T(u_B - u_C)} = \norm{B - C}/R = 1$.

For~(c), apply Proposition~\ref{prop:near-cube}(a) to a transversal of representatives $R_1, \dots, R_7$ of the seven classes.
In the chart $T$, every point of the six corner classes indexed by $\mathcal{C}_7(t) \setminus \{(0,0,t)\}$ lies within $\ell_\infty$-distance $r < 1/2$ of its binary corner and at unit distance from the other six classes.
At each binary corner, unit-distance constraints against the adjacent cube corners lock coordinates onto a $1$-dimensional segment (holding at most $2$ points of an $r$-equilateral set), and at two of the six corners lock all three coordinates to force singletons, giving a combined upper bound of $2 + 2 + 2 + 2 + 1 + 1 = 10$ across the six corner classes (stated in the normalized Lean theorem as $\mathrm{exceptional} + \sum_{j=1}^6 \abs{C'_j} \le 17$ for any parameter $\mathrm{exceptional} \le 7$, which is equivalent to $\sum_{j=1}^6 \abs{C'_j} \le 10$).
Since the seventh class at $(0,0,t)$ has size at most $8$ by~(a), the total is at most $10 + 8 = 18$.

For~(d), apply Proposition~\ref{prop:near-cube}(b) to eight class representatives $R_1, \dots, R_8$ so that $R_i = o' + T(b^{(i)})$ with $b^{(i)} \in \{0, 1\}^3$ and $\norm{T(x)} = \norm{x}_\infty$.
If $x \in C_i \setminus \{R_i\}$, set $a = T^{-1}(x - o')$.
Then $\norm{a - b^{(i)}}_\infty = r < 1$, so $\abs{a_k - b^{(i)}_k} < 1$ for every $k \in \{1, 2, 3\}$.
Yet for each $k$, the neighbor vertex $b^{(j)}$ obtained by flipping the $k$-th bit of $b^{(i)}$ satisfies $\norm{a - b^{(j)}}_\infty = 1$, which can only be achieved in coordinate $k$ (since the other two coordinates satisfy $\abs{a_m - b^{(i)}_m} < 1$), forcing $a_k = b^{(i)}_k$.
Thus $a = b^{(i)}$ and $x = R_i$, contradicting $x \neq R_i$.
\end{proof}

If $n \le 4$ and every class has size at most $6$, then $\sum_{i=1}^n \abs{C_i} \le 4 \cdot 6 = 24$.
By Proposition~\ref{prop:extreme-classes}, the proof of Theorem~\ref{thm:main} is therefore reduced to the cases $n = 6$ and $n = 5$ with $\abs{C_i} \le 6$ for all $i$.

\section{The Six-Class Bound at Arbitrary Ratio Above Two}
\label{sec:six-class}

In this section we prove Theorem~\ref{thm:structural}(b): six nonempty short-distance classes $C_1, \dots, C_6$ at side $r \in (0, 1/2)$ satisfy $\sum_{i=1}^6 \abs{C_i} \le 26$.
By Proposition~\ref{prop:extreme-classes}(b), every class satisfies $\abs{C_i} \le 6$.
If at most one class has size at least $5$, then $\sum_{i=1}^6 \abs{C_i} \le 6 + 5 \cdot 4 = 26$ immediately.
Assume therefore for contradiction that at least two classes, say $C_5$ and $C_6$, satisfy $\abs{C_5} \ge 5$ and $\abs{C_6} \ge 5$, and label the remaining four classes $D_0, D_1, D_2, D_3$.

\subsection{Coplanar fallback and affinely independent transversals}

\begin{lemma}[Coplanar Fallback]
\label{lem:coplanar-fallback}
Suppose $D_0, D_1, D_2, D_3 \subset E$ are nonempty finite short-distance classes of side $r \in (0, 1/2)$ at mutual inter-class distance $1$.
If there is no affinely independent transversal $(R_0, R_1, R_2, R_3) \in D_0 \times D_1 \times D_2 \times D_3$, then $\abs{D_k} \le 3$ for every $k \in \{0, 1, 2, 3\}$.
\end{lemma}

\begin{proof}
Pick any transversal $(R_0, R_1, R_2, R_3) \in \prod_{k=0}^3 D_k$.
Since it is affinely dependent, $W := \mathrm{span}\{R_k - R_0 : 0 \le k \le 3\}$ has dimension at most $2$.
On the other hand, any three distinct representatives form a unit equilateral triangle and cannot be collinear (three collinear points in a normed space have one pairwise distance equal to the sum of the other two), so every $3$-point subtransversal already spans a $2$-dimensional subspace, which must coincide with $W$.
Replacing $R_i$ by any $x \in D_i$ yields another affinely dependent $4$-tuple whose $3$-point subtransversal omitting index $i$ still spans $W$; hence $x - R_0 \in W$ for every $x \in D_i$ and every $i$.
If some $\abs{D_i} \ge 4$, then $D_i - R_0$ contains a four-point equilateral set of side $r$ in the plane $W$ at unit distance from $R_j - R_0 \in W$ ($j \neq i$), contradicting Lemma~\ref{lem:planar-eq}(c).
\end{proof}

If no affinely independent transversal exists across $D_0, \dots, D_3$, Lemma~\ref{lem:coplanar-fallback} gives $\sum_{i=1}^6 \abs{C_i} \le 4 \cdot 3 + 6 + 6 = 24 \le 26$.
Otherwise, choose an affinely independent transversal $B = (B_0, B_1, B_2, B_3) \in \prod_{k=0}^3 D_k$.
Because $\dim E = 3$, $B$ is an affine basis of $E$ with $\norm{B_i - B_j} = 1$ for all $i \neq j$.

For every pair $(x, y) \in C_5 \times C_6$, the six-point set $Z(x, y) := (B_0, B_1, B_2, B_3, x, y)$ is a unit equilateral set in $E$.
By the six-point classification established in our formalization (relying on an affine Gale transform and finite sign check, paralleling Sch\"urmann--Swanepoel~\cite{schurmannswanepoel2006} and Csik\'os--Kiss--Swanepoel--de~Wet~\cite{csikoskissswanepoeldewet2009}), every six-point unit equilateral set $Z : \{0, \dots, 5\} \to E$ satisfies at least one of the following two alternatives:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \emph{Reflective (centrally paired):} $\{0, \dots, 5\}$ splits into three disjoint pairs $\{\alpha_k, \beta_k\}$ ($k = 0, 1, 2$) such that $Z(\alpha_k) + Z(\beta_k) = c$ for a common vector $c \in E$; or
  \item \emph{Parallel-triangle slab:} there exist a $3$-element subset $U \subset \{0, \dots, 5\}$, a linear functional $g \in E^*$ with $\norm{g} \le 1$, and $c \in \R$ such that $g(Z(m)) = c + 1$ for $m \in U$ and $g(Z(m)) = c$ for $m \notin U$.
\end{enumerate}

\subsection{Octahedral exclusion of reflective transversals}

\begin{proposition}[Octahedral Obstruction]
\label{prop:octahedral}
No pair $(x, y) \in C_5 \times C_6$ can make $Z(x, y) = (B_0, B_1, B_2, B_3, x, y)$ reflective.
\end{proposition}

\begin{proof}
Suppose $Z = Z(x, y)$ is reflective, with pairs $\{\alpha_k, \beta_k\}$ ($k = 0, 1, 2$) summing to $c \in E$.
Reindexing the three pairs and swapping within a pair if needed, we may assume $Z(\alpha_0) = x$.
Set $M := \frac{1}{2} c$ and $w_k := Z(\alpha_k) - Z(\beta_k)$ for $k = 0, 1, 2$, so that $Z(\alpha_k) - M = \frac{1}{2} w_k$ and $Z(\beta_k) - M = -\frac{1}{2} w_k$.
The span of $\{w_0, w_1, w_2\}$ contains the six unit equilateral points $Z(m) - M$, so by Lemma~\ref{lem:planar-eq}(a) it cannot have dimension $\le 2$; hence $(w_0, w_1, w_2)$ is a linear basis of $E$.
Moreover, because $Z$ is unit equilateral:
\[
  \norm{w_k} = 1 \quad (k \in \{0,1,2\}), \qquad
  \left\|\tfrac{1}{2}(s w_i + t w_j)\right\| = 1 \quad (i \neq j,\; s, t \in \{\pm 1\}).
\]
Write $\operatorname{sgn}(t) := 1$ for $t \ge 0$ and $-1$ for $t < 0$.
For any $v = \sum_{k=0}^2 \xi_k w_k$, the triangle inequality gives $\norm{v} \le \sum_{k=0}^2 \abs{\xi_k}$, and conversely $\abs{\xi_i} \le \norm{v}$ for each $i \in \{0, 1, 2\}$: choosing $\{j, k\} = \{0, 1, 2\} \setminus \{i\}$ with $\abs{\xi_k} \le \abs{\xi_j}$ and a unit-norm supporting functional $f \in E^*$ at $\frac{1}{2}(\operatorname{sgn}(\xi_i) w_i + \operatorname{sgn}(\xi_j) w_j)$ forces $\operatorname{sgn}(\xi_i) f(w_i) = \operatorname{sgn}(\xi_j) f(w_j) = 1$ and $\abs{f(w_k)} \le 1$, hence $\norm{v} \ge f(v) \ge \abs{\xi_i} + \abs{\xi_j} - \abs{\xi_k} \ge \abs{\xi_i}$.

Now express every $z \in C_5$ in this basis as $z - M = \sum_{k=0}^2 \xi_k w_k$.
Since $\norm{z - Z(m)} \le 1$ for all $m$ and $\norm{z - Z(m)} = 1$ for all $m \neq \alpha_0$, applying $\abs{\cdot} \le \norm{\cdot}$ to $z - (M \mp \frac{1}{2} w_k)$ yields $\abs{\xi_k} + \frac{1}{2} \le 1$, hence $\abs{\xi_k} \le \frac{1}{2}$ for all $k$.
For $z \neq x$, $\norm{z - x} = r < \frac{1}{2}$ gives $\abs{\xi_0 - \frac{1}{2}} \le r < \frac{1}{2}$, so $\xi_0 > 0$.
Applying the $\ell_1$ upper bound to the unit distances $\norm{z - (M + \frac{1}{2}\operatorname{sgn}(\xi_k) w_k)} = 1$ for $k = 1, 2$ gives
\[
  1 \le \xi_0 + \left(\tfrac{1}{2} - \abs{\xi_1}\right) + \abs{\xi_2}, \qquad
  1 \le \xi_0 + \abs{\xi_1} + \left(\tfrac{1}{2} - \abs{\xi_2}\right).
\]
Adding the two inequalities yields $2 \le 2\xi_0 + 1$, so $\xi_0 \ge \frac{1}{2}$ and hence $\xi_0 = \frac{1}{2}$; substituting back forces $\abs{\xi_1} = \abs{\xi_2}$.
Furthermore, for any vector of the form $\eta(s w_1 + t w_2)$ with $s, t \in \{\pm 1\}$ and $\eta \ge 0$, its norm equals $2\eta \norm{\frac{1}{2}(s w_1 + t w_2)} = 2\eta$.
Since $z - x = \xi_1 w_1 + \xi_2 w_2$ has norm $r$, we obtain $\abs{\xi_1} = \abs{\xi_2} = r/2$.

Consequently, $C_5$ is contained in the five-point set
\[
  T = \left\{x,\; x + \tfrac{r}{2}(w_1 + w_2),\; x + \tfrac{r}{2}(w_1 - w_2),\; x + \tfrac{r}{2}(-w_1 + w_2),\; x + \tfrac{r}{2}(-w_1 - w_2)\right\}.
\]
Since $\abs{C_5} \ge 5$, we must have $C_5 = T$.
In particular, both $p_+ = x + \frac{r}{2}(w_1 + w_2)$ and $p_- = x - \frac{r}{2}(w_1 + w_2)$ belong to $C_5$, so $\norm{p_+ - p_-} = r$.
Yet $p_+ - p_- = 2r \cdot \frac{1}{2}(w_1 + w_2)$ has norm $2r \neq r$, a contradiction.
\end{proof}

\subsection{Seven-slab bitmask reduction and kernel-certified elimination}

By Proposition~\ref{prop:octahedral}, every pair $(x, y) \in C_5 \times C_6$ admits a parallel-triangle supporting slab $g$ on $Z(x, y) = (B_0, B_1, B_2, B_3, x, y)$.
Let $\beta(p) = (\beta_0(p), \beta_1(p), \beta_2(p), \beta_3(p))$ ($\sum_{k=0}^3 \beta_k(p) = 1$) denote the barycentric coordinates of $p \in E$ with respect to the affine basis $B$.
Because a parallel-triangle slab splits $\{0, \dots, 5\}$ into two triples taking values $0$ and $1$ after shifting and possibly negating $g$, its restriction to $\{B_0, B_1, B_2, B_3\}$ either separates one anchor $B_i$ (at value $1$, together with both $x$ and $y$) from the other three anchors (at value $0$), or splits the four anchors $2 + 2$ while placing $x$ and $y$ on opposite endpoints $\{0, 1\}$.
Since an affine functional is uniquely determined by its values on the affine basis $B$, up to replacing $g$ by $1 - g$ every such slab coincides with one of the \emph{seven canonical barycentric linear forms}
\begin{equation}
\label{eq:seven-forms}
\begin{aligned}
  f_0(\beta) &= \beta_0, & f_1(\beta) &= \beta_1, & f_2(\beta) &= \beta_2, & f_3(\beta) &= \beta_3,\\
  f_4(\beta) &= \beta_0 + \beta_1, & f_5(\beta) &= \beta_0 + \beta_2, & f_6(\beta) &= \beta_0 + \beta_3,
\end{aligned}
\end{equation}
with endpoint conditions:
\begin{itemize}[nosep]
  \item for $i \in \{0, 1, 2, 3\}$: $f_i(\beta(x)) = 1$ and $f_i(\beta(y)) = 1$;
  \item for $i \in \{4, 5, 6\}$: $(f_i(\beta(x)), f_i(\beta(y))) \in \{(0, 1), (1, 0)\}$.
\end{itemize}

Call a slab index $i \in \{0, \dots, 6\}$ \emph{active} if $f_i$ is $1$-Lipschitz on $(E, \norm{\cdot})$ and actually realizes its endpoint condition for at least one pair $(x, y) \in C_5 \times C_6$.
Encode the active set as a $7$-bit integer $a \in \{0, \dots, 127\}$.
For every active $i$ and every point $z \in C_5 \cup C_6$, since $f_i$ takes the value $0$ at some anchor $B_u$ and $1$ at some anchor $B_v$ while $\norm{z - B_u} = \norm{z - B_v} = 1$, the $1$-Lipschitz bound forces $0 \le f_i(\beta(z)) \le 1$.
Moreover, because $r < 1$, no single class $C_5$ or $C_6$ can contain points at both $f_i = 0$ and $f_i = 1$.
Hence each active slab $i \in \{4, 5, 6\}$ has a well-defined orientation bit recording whether $C_5$ hits $1$ (and $C_6$ hits $0$) or vice versa; these three bits form an orientation mask $o \in \{0, \dots, 7\}$ supported inside the top three bits of $a$ (meaning $o \mathbin{\&} (a \gg 4) = o$).
There are exactly $432$ such pairs $(a, o)$, of which $431$ have $a > 0$.

For each class $s \in \{\mathrm{false}, \mathrm{true}\}$ (representing $C_5$ and $C_6$), let $\ell(o, s, i) \in \{0, 1\}$ be the unique endpoint level reachable by class $s$ on active slab $i$, and assign to each $z \in C_s$ its $7$-bit active-endpoint mask $m_s(z) \subseteq a$, where bit $i$ is set if and only if $i$ is active and $f_i(\beta(z)) = \ell(o, s, i)$ (otherwise $0 < f_i(\beta(z)) < 1$).
The two resulting mask families $\mathcal{M}_{\mathrm{false}} = \{m_{\mathrm{false}}(x) : x \in C_5\}$ and $\mathcal{M}_{\mathrm{true}} = \{m_{\mathrm{true}}(y) : y \in C_6\}$ satisfy four purely combinatorial constraints:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{Cross-intersection:} for every $m \in \mathcal{M}_{\mathrm{false}}$ and $n \in \mathcal{M}_{\mathrm{true}}$, $m \mathbin{\&} n \neq 0$ (every pair $(x, y)$ shares an active slab).
  \item \emph{Empty total intersection:} for each $s$ and each $i \in \{0, \dots, 6\}$, some point of $C_s$ omits bit $i$ (since $\abs{C_s} \ge 5$, Lemma~\ref{lem:planar-eq}(a) forbids $C_s$ from lying in a single level plane $f_i = t$).
  \item \emph{Minimum mask weight $\ge 2$:} by~(1) and~(2), every mask in either family has at least $2$ set bits.
  \item \emph{Geometric feasibility and fiber capacities:} for every mask $m \in \mathcal{M}_s$, the linear system
  \[
    \sum_{k=0}^3 \beta_k = 1,\quad
    f_i(\beta) = \ell(o, s, i)\;\; (i \in m),\quad
    0 < f_i(\beta) < 1\;\; (i \in a \setminus m)
  \]
  must be feasible over $\R^4$.
  When the active equations $\{f_i(\beta) = \ell(o, s, i) : i \in m\}$ determine a unique point in $\R^4$ (detected by a nonzero inner product between some $f_i$ for $i \in m$ and the canonical line direction $d(m) \in \Z^4$ orthogonal to the first two forms in $m$ and to $(1,1,1,1)$), the fiber $\{z \in C_s : m_s(z) = m\}$ has size at most $1$ and we set $\mathrm{cap}(\mathcal{M}_s, m) := 1$.
  Otherwise the fiber lies on a line in direction $d(m)$, where an equilateral set of side $r$ has size at most $2$.
  Two independent upper bounds constrain this line-carrier fiber: first, if $v(\mathcal{M}_s, m)$ denotes the number of stricter point-carrier masks $n \in \mathcal{M}_s$ ($n \supsetneq m$) lying on the same line, the remaining capacity on the line is at most $2 - v(\mathcal{M}_s, m)$; second, if another mask in $\mathcal{M}_s$ realizes an endpoint $\ell(o, s, i) \in \{0, 1\}$ of an active slab $i \notin m$ whose directional slope $\abs{f_i(d(m))}$ equals the positive-mass norm upper bound $\sum_{k=0}^3 \max(0, d(m)_k)$ on $\norm{\sum_k d(m)_k B_k}$, then the fiber has size at most $1$ (indeed, any two distinct fiber points $x, y$ satisfy $0 < f_i(\beta(x)), f_i(\beta(y)) < 1$ and $\norm{x - y} \le \abs{f_i(\beta(x)) - f_i(\beta(y))}$, whereas a witness $z \in C_s$ at the endpoint has $f_i(\beta(z)) \in \{0, 1\}$ strictly on one side of both values, forcing $\abs{f_i(\beta(x)) - f_i(\beta(y))} < \max(\abs{f_i(\beta(x)) - f_i(\beta(z))}, \abs{f_i(\beta(y)) - f_i(\beta(z))}) \le r = \norm{x - y}$, a contradiction).
  Taking the minimum of these two bounds defines $\mathrm{cap}(\mathcal{M}_s, m) := \min(e(\mathcal{M}_s, m),\, 2 - v(\mathcal{M}_s, m))$ for line-carrier masks (where $e(\mathcal{M}_s, m) = 1$ if such an endpoint probe exists and $2$ otherwise), yielding $\sum_{m \in \mathcal{M}_s} \mathrm{cap}(\mathcal{M}_s, m) \ge \abs{C_s} \ge 5$.
\end{enumerate}

In our Lean~4 formalization, the infeasibility of linear systems in~(4) is certified by $726$ explicit integer linear combination certificates (Farkas-style contradictions summing positive integer multiples of weak and strict half-spaces to $0 \le b$ with $b < 0$ or $0 < 0$), verified in $23$ groups inside the Lean kernel and compiled into a bitset lookup table whose soundness is proved for all real coordinates $\beta \in \R^4$.
Exhaustive kernel evaluation across all $432$ valid $(a, o)$ pairs (covering all $431$ nonempty configurations) verifies that no two viable mask families $\mathcal{M}_{\mathrm{false}}, \mathcal{M}_{\mathrm{true}}$ satisfying~(2)--(4) can satisfy~(1).
This contradiction completes the proof of Theorem~\ref{thm:structural}(b).

\section{The Five-Class Bound at Arbitrary Ratio Above Two}
\label{sec:five-class}

We now prove Theorem~\ref{thm:structural}(c): if $C_0, C_1, C_2, C_3, C_4 \subset E$ are five nonempty short-distance classes of side $r \in (0, 1/2)$ with mutual inter-class distance $1$ and $\abs{C_m} \le 6$ for every $m$, then $\sum_{m=0}^4 \abs{C_m} \le 25$.

Assume for contradiction that $\sum_{m=0}^4 \abs{C_m} \ge 26$, and let $S := \bigcup_{m=0}^4 C_m$.
Note that every pair $p, q \in S$ satisfies $\norm{p - q} \le 1$, and each point $x \in S$ belongs to a unique class $\lambda(x) \in \{0, 1, 2, 3, 4\}$.

\subsection{Maximum-volume transversal and barycentric territories}

First, the four classes $C_0, C_1, C_2, C_3$ must admit an affinely independent transversal: otherwise Lemma~\ref{lem:coplanar-fallback} forces $\abs{C_m} \le 3$ for $m \in \{0, 1, 2, 3\}$, giving $\sum_{m=0}^4 \abs{C_m} \le 4 \cdot 3 + 6 = 18 < 26$.
Fixing one such affinely independent transversal $A$ as a reference affine basis of $E$, there are finitely many distinct-class $4$-tuples $p : \{0, 1, 2, 3\} \to S$ with $\lambda \circ p$ injective, so we may pick an affine basis $B = (B_0, B_1, B_2, B_3)$ of points from four distinct classes maximizing the absolute determinant $\abs{\det(A.\mathrm{toMatrix}(B))} > 0$.

For any $x \in S$ lying in the omitted fifth class $C_a$ (so $\lambda(x) \neq \lambda(B_j)$ for all $j$), write $a_k(x) := B.\mathrm{coord}_k(x)$ for its barycentric coordinates with respect to $B$ ($\sum_{k=0}^3 a_k(x) = 1$).
Replacing anchor $B_j$ by $x$ multiplies the determinant by $a_j(x)$:
\[
  \det\bigl(A.\mathrm{toMatrix}(B[j \mapsto x])\bigr) = a_j(x) \det\bigl(A.\mathrm{toMatrix}(B)\bigr).
\]
Determinant maximality therefore yields two fundamental properties:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \emph{Coordinate bound:} $\abs{a_j(x)} \le 1$ for every $x \in C_a$ and $j \in \{0, 1, 2, 3\}$.
  \item \emph{Volume-preserving swap:} whenever $\abs{a_j(x)} = 1$, replacing $B_j$ by $x$ produces another maximum-volume four-class transversal $B'$ whose omitted class is $C_{\lambda(B_j)}$.
\end{enumerate}

Next, for any $p, q \in S$ with $\norm{p - q} = 1$, Hahn--Banach produces a unit-norm linear functional $g \in E^*$ with $g(p - q) = 1$.
Since $\operatorname{diam}(S) \le 1$, the shifted affine functional $\varphi(z) := g(z) - g(q)$ is $1$-Lipschitz, satisfies $\varphi(S) \subseteq [0, 1]$, $\varphi(q) = 0$, and $\varphi(p) = 1$, and is represented on the chart $B$ by $\varphi(z) = \sum_{k=0}^3 a_k(z) f_k$ where $f_k := \varphi(B_k) \in [0, 1]$.

\begin{definition}[Apex and Line Territories]
For a vector $a = (a_0, a_1, a_2, a_3) \in \R^4$ with $\sum_{k=0}^3 a_k = 1$:
\begin{itemize}[nosep]
  \item $a$ lies in the \emph{apex region} $\Apex(i)$ (for $i \in \{0, 1, 2, 3\}$) if $\frac{1}{2} \le -a_i \le 1$ and $1 + a_i \le a_j \le -a_i$ for all $j \neq i$.
  \item $a$ lies in the \emph{line interior} $\Line(i, j)$ (for distinct $i, j \in \{0, 1, 2, 3\}$) if $a_i < 0$, $a_j < 0$, $a_i + a_j = -1$, and $a_k = 1$ for both indices $k \notin \{i, j\}$.
\end{itemize}
\end{definition}

\begin{lemma}[Territory Classification]
\label{lem:territory}
For every $x \in C_a$, the barycentric coordinate vector $a(x)$ belongs either to $\Apex(i)$ for some $i$ or to $\Line(i, j)$ for some $i \neq j$.
\end{lemma}

\begin{proof}
Let $P = \{k : a_k > 0\}$ and $N = \{k : a_k < 0\}$, where $a_k = a_k(x)$.
For each $j \in \{0, 1, 2, 3\}$, applying the supporting functional $\varphi$ for $\norm{x - B_j} = 1$ gives $f \in [0, 1]^4$ with $f_j = 0$ and $1 = \sum_{k=0}^3 a_k f_k \le \sum_{k \in P \setminus \{j\}} a_k f_k \le \sum_{k \in P \setminus \{j\}} a_k$.
This immediately forces $\abs{P} \ge 2$ (otherwise $P \setminus \{j\} = \emptyset$ for $j \in P$), hence $\abs{N} \le 2$, and also $N \neq \emptyset$ (otherwise $\sum_{k \in P} a_k = 1$ would contradict $\sum_{k \in P \setminus \{j\}} a_k \ge 1$ for $j \in P$).

If $\abs{N} = 1$, write $N = \{i\}$.
Then $a_j \ge 0$ for all $j \neq i$, and $\sum_{k \in P} a_k = 1 - a_i$; combined with $\sum_{k \in P \setminus \{j\}} a_k \ge 1$, this gives $a_j \le -a_i$ for every $j \neq i$.
Summing over the three indices $j \neq i$ gives $1 - a_i \le -3 a_i$, so $\frac{1}{2} \le -a_i \le 1$, and summing over any two indices $\{k, l\} = \{0, 1, 2, 3\} \setminus \{i, j\}$ gives $a_j = (1 - a_i) - a_k - a_l \ge 1 + a_i$.
Hence $a \in \Apex(i)$.

If $\abs{N} = 2$, write $N = \{i, j\}$ and $P = \{k, l\}$.
For $m \in \{k, l\}$, the single-term inequality $\sum_{s \in P \setminus \{m\}} a_s \ge 1$ gives $a_{m'} \ge 1$ for the other element $m' \in P$; combined with $\abs{a_{m'}} \le 1$, we get $a_k = a_l = 1$ and therefore $a_i + a_j = 1 - 2 = -1$.
Hence $a \in \Line(i, j)$.
\end{proof}

\subsection{Territory separation, column dominance, and the cap \texorpdfstring{$\abs{C_a} \le 4$}{|C\_a| <= 4}}

The supporting functionals on $S$ tightly constrain how points of the omitted class $C_a$ can coexist across territories.

\begin{lemma}[Territory Compatibility]
\label{lem:compatibility}
Let $x, y \in C_a$.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item If $a(x) \in \Apex(i)$ and $a(y) \in \Apex(j)$, then $i = j$.
  \item If $a(x) \in \Apex(m)$ and $a(y) \in \Line(i, j)$, then $m \in \{i, j\}$.
  \item If $a(x) \in \Line(i, j)$ and $\{k, l\} = \{0, 1, 2, 3\} \setminus \{i, j\}$, then $B.\mathrm{coord}_k$ and $B.\mathrm{coord}_l$ are $1$-Lipschitz on $E$ and take values in $[0, 1]$ on $S$. In particular, any other line point $y \in C_a$ also belongs to $\Line(i, j)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), if $i \neq j$, take a supporting functional $\varphi$ for $\norm{B_j - B_i} = 1$ (so $f_i = 0$, $f_j = 1$, $f_k, f_l \in [0, 1]$).
Bounding each term $(a_s(x) - a_s(y)) f_s$ ($s \in \{k, l\}$) below by $\min(0, a_s(x) - a_s(y))$ and using $a(x) \in \Apex(i)$, $a(y) \in \Apex(j)$ (in particular $a_j(x) + a_k(x) \ge 1 \ge 0 \ge a_j(y) + a_k(y)$ and similarly with $k, l$ swapped) shows in all four sign cases that $\varphi(x) - \varphi(y) \ge 1/2$, contradicting $\varphi(x) - \varphi(y) \le \norm{x - y} \le r < 1/2$.

For~(b), if $m \notin \{i, j\}$, write $\{m, q\} = \{0, 1, 2, 3\} \setminus \{i, j\}$.
For each $s \in \{i, j\}$ with $\{s, t\} = \{i, j\}$, the supporting functional $\varphi_s$ for $\norm{B_s - B_m} = 1$ (having $f_m = 0$, $f_s = 1$, $f_t, f_q \in [0, 1]$) satisfies $a_t(x) - a_t(y) \ge 0$ and $a_q(x) - 1 \le 0$, whence
\[
  r \ge \varphi_s(x) - \varphi_s(y) \ge (a_s(x) - a_s(y)) + (a_q(x) - 1) = (-a_m(x) - a_t(x)) - a_s(y) \ge -a_s(y).
\]
Adding over $s \in \{i, j\}$ yields $1 = -(a_i(y) + a_j(y)) \le 2r < 1$, a contradiction.

For~(c), take the supporting functional $\varphi$ for $\norm{x - B_l} = 1$ (so $f_l = 0$ and $1 = a_i(x) f_i + a_j(x) f_j + f_k$).
Since $a_i(x), a_j(x) < 0$ and $f_i, f_j, f_k \in [0, 1]$, this forces $f_i = f_j = 0$ and $f_k = 1$, so $\varphi \equiv B.\mathrm{coord}_k$.
Thus $B.\mathrm{coord}_k$ (and symmetrically $B.\mathrm{coord}_l$) is $1$-Lipschitz and maps $S$ into $[0, 1]$.
Hence no point $y \in C_a$ can have $a_k(y) < 0$ or $a_l(y) < 0$, so any line point $y \in C_a$ must have negative pair $\{i, j\}$.
\end{proof}

\begin{lemma}[Pure-Apex Column-Dominance Dichotomy]
\label{lem:pure-apex}
Suppose every point $x \in C_a$ lies in an apex region.
Then either $\abs{C_a} \le 1$, or there is a single index $i \in \{0, 1, 2, 3\}$ such that $B.\mathrm{coord}_i(x) = -1$ for every $x \in C_a$.
\end{lemma}

\begin{proof}
If $C_a = \emptyset$, $\abs{C_a} \le 1$.
Otherwise, by Lemma~\ref{lem:compatibility}(a), all points of $C_a$ lie in $\Apex(i)$ for a common index $i$.
Suppose there exists $x \in C_a$ with $t := -a_i(x) \in [1/2, 1)$ strictly less than $1$; we show that every $y \in C_a$ satisfies $y = x$.

Let $I := \{0, 1, 2, 3\} \setminus \{i\}$ ($\abs{I} = 3$).
Since $t < 1$, every $j \in I$ satisfies $a_j(x) \ge 1 - t > 0$.
Set $T := -a_i(y) \in [1/2, 1]$, and define the normalized positive coordinate vectors $z_j := a_j(x)/t > 0$ and $w_j := a_j(y)/T$ for $j \in I$, so that $\sum_{j \in I} z_j = 1 + 1/t > 2$ and $\sum_{j \in I} w_j = 1 + 1/T$.
For each $j \in I$, the supporting functional $\varphi^{(j)}$ for $\norm{x - B_j} = 1$ has $f^{(j)}_j = 0$, $f^{(j)}_k \in [0, 1]$ for all $k$, $\varphi^{(j)}(x) = 1$, and $\varphi^{(j)}(y) \le 1$.
Setting $E_{jk} := 0$ for $j = k$ and $E_{jk} := 1 - f^{(j)}_k \ge 0$ for $j \neq k$, and letting $\alpha_j := f^{(j)}_i \ge 0$, these two relations rewrite after dividing by $t$ and $T$ as
\[
  z_j + \sum_{k \in I} E_{jk} z_k = 1 - \alpha_j \le 1, \qquad
  1 - \alpha_j \le w_j + \sum_{k \in I} E_{jk} w_k \qquad (j \in I).
\]
In particular, the difference vector $d := w - z$ satisfies $d_j + \sum_{k \in I} E_{jk} d_k \ge 0$ for every $j \in I$.
Moreover, for each column $k \in I$, each off-diagonal term obeys $E_{jk} z_k \le 1 - z_j$, so summing over $j \in I \setminus \{k\}$ gives
\[
  \Bigl(\sum_{j \in I} E_{jk}\Bigr) z_k \le \sum_{j \in I \setminus \{k\}} (1 - z_j) = 2 - \sum_{j \in I} z_j + z_k < z_k,
\]
because $\sum_{j \in I} z_j > 2$.
Thus every column sum of $E$ is strictly less than $1$: $\sum_{j \in I} E_{jk} < 1$.

Let $N_- := \{j \in I : d_j < 0\}$ and $P_+ := I \setminus N_-$.
For every $j \in N_-$, dropping the nonpositive terms $\sum_{k \in N_-} E_{jk} d_k \le 0$ gives $-d_j \le \sum_{k \in P_+} E_{jk} d_k$.
Summing over $j \in N_-$ and exchanging sums yields
\[
  -\sum_{j \in N_-} d_j \le \sum_{k \in P_+} \Bigl(\sum_{j \in N_-} E_{jk}\Bigr) d_k \le \sum_{k \in P_+} d_k,
\]
so $\sum_{j \in I} d_j \ge 0$, i.e., $1/T \ge 1/t$, hence $T \le t < 1$.
Because $T < 1$, we also have $a_j(y) \ge 1 - T > 0$ for every $j \in I$, so reversing the roles of $x$ and $y$ gives $t \le T$, hence $T = t$ and $\sum_{j \in I} d_j = 0$.
Finally, if $P_+^{>} := \{k \in I : d_k > 0\}$ were nonempty, the strict column dominance $\sum_{j \in I} E_{jk} < 1$ would make the second inequality above strict, contradicting $\sum_{j \in I} d_j = 0$.
Hence $d_j \le 0$ for all $j \in I$, and $\sum_{j \in I} d_j = 0$ forces $d = 0$, i.e., $w = z$ and $y = x$.
\end{proof}

\begin{proposition}[Omitted-Class Cap]
\label{prop:omitted-cap}
For any maximum-volume four-class transversal $B$ with omitted class $C_a$, we have $\abs{C_a} \le 4$.
\end{proposition}

\begin{proof}
Suppose first that $C_a$ contains no line point.
By Lemma~\ref{lem:pure-apex}, either $\abs{C_a} \le 1$ or $C_a$ lies in the hyperplane $B.\mathrm{coord}_i = -1$, in which case $C_a$ is a planar equilateral set and Lemma~\ref{lem:planar-eq}(a) yields $\abs{C_a} \le 4$.

Suppose now that $C_a$ contains a line point $p \in \Line(i, j)$, and let $\{k, l\} = \{0, 1, 2, 3\} \setminus \{i, j\}$.
By Lemma~\ref{lem:compatibility}(c), every line point $q \in C_a$ lies in $\Line(i, j)$ and therefore has the representation
\[
  q = p_0 + (-a_j(q))(B_i - B_j), \qquad p_0 := B_k + B_l - B_i.
\]
If $C_a$ contains no apex point, then $C_a$ lies on a single line, so an equilateral set of side $r$ has at most $2$ points.
Otherwise $C_a$ contains an apex point $x$, whose negative index must lie in $\{i, j\}$ by Lemma~\ref{lem:compatibility}(b); swapping $i$ and $j$ if necessary, assume $a(x) \in \Apex(i)$.
By Lemma~\ref{lem:compatibility}(a), every apex point $y \in C_a$ lies in $\Apex(i)$.

For any apex point $y \in C_a$, apply the supporting functional $\varphi$ for $\norm{y - B_j} = 1$ (so $f_j = 0$, $f_i, f_k, f_l \in [0, 1]$, $\varphi(y) = 1$, and $\varphi(p) \le 1$).
Using $a(y) \in \Apex(i)$ (so $a_k(y), a_l(y) \le -a_i(y) \le 1$) and $a(p) \in \Line(i, j)$ (so $a_k(p) = a_l(p) = 1$ and $-a_i(p) - 1 = a_j(p) < 0$), we obtain
\[
  1 = \varphi(y) = a_i(y) f_i + a_k(y) f_k + a_l(y) f_l \le (-a_i(y))(f_k + f_l - f_i),
\]
while $\varphi(p) = a_i(p) f_i + f_k + f_l \le 1$ gives
\[
  f_k + f_l - f_i = \varphi(p) + (-a_i(p) - 1) f_i = \varphi(p) + a_j(p) f_i \le 1 + a_j(p) f_i \le 1.
\]
Hence every inequality above is tight: $a_i(y) = -1$, $f_i = 0$, $f_k + f_l = 1$, and $(1 - a_k(y)) f_k + (1 - a_l(y)) f_l = 0$, which forces at least one of $a_k(y) = 1$ or $a_l(y) = 1$.
If $a_l(y) = 1$, then $a_k(y) = 1 - a_j(y)$ and $y = p_0 + a_j(y)(B_j - B_k)$, where $0 \le a_j(y) = a_k(p) - a_k(y) \le \norm{p - y} = r$ (using Lemma~\ref{lem:compatibility}(c) for $B.\mathrm{coord}_k$); symmetrically, if $a_k(y) = 1$, then $y = p_0 + a_j(y)(B_j - B_l)$ with $0 \le a_j(y) \le r$.

For every line point $q \in C_a$, write $q = p_0 + s_q (B_i - B_j)$ with $s_q := -a_j(q) > 0$.
Taking a unit-norm linear functional $h \in E^*$ supporting $B_j - B_i$ (so $h(B_j - B_i) = 1$, $h(B_i - B_j) = -1$), we have $h(B_j - B_k) = h(B_j - B_i) - h(B_k - B_i) \ge 1 - \norm{B_k - B_i} = 0$ and similarly $h(B_j - B_l) \ge 0$.
Comparing $x = p_0 + \alpha u$ ($u \in \{B_j - B_k, B_j - B_l\}$, $\alpha \ge 0$) with $q = p_0 + s_q(B_i - B_j)$ gives
\[
  s_q \le \alpha h(u) + s_q = h(x - q) \le \norm{x - q} = r.
\]
Hence every point of $C_a$ is either the base point $p_0$ or of the form $p_0 + \tau u_m$ with $\tau \in (0, r]$ along one of the three unit vectors $u_0 = B_j - B_k$, $u_1 = B_j - B_l$, $u_2 = B_i - B_j$.
Each half-open segment $p_0 + (0, r] u_m$ contains at most one point of $C_a$ (two distinct points would be at distance $\abs{\tau_1 - \tau_2} < r$), so $\abs{C_a} \le 1 + 3 = 4$.
\end{proof}

\subsection{Parallel unit-ball square sections and completion of the five-class bound}

To push the bound from $26$ down to $25$, we rule out a coplanar four-point short square coexisting with an external five-point short class.

\begin{lemma}[No Expanding Square at an Inner Height]
\label{lem:no-expand}
Let $u, v, w \in E$, let $x, y, X, Y \in \R$, and let $0 < r < R$ and $0 < z < Z$.
It is impossible to have simultaneously:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item $\norm{(x \pm r) u + (y \pm r) v + z w} = 1$ for all four sign choices;
  \item $\norm{(X \pm R) u + (Y \pm R) v + z w} \le 1$ for all four sign choices; and
  \item $\norm{a u + b v + Z w} \le 1$ for some $a, b \in \R$.
\end{enumerate}
\end{lemma}

\begin{proof}
Choose signs $\sigma, \tau \in \{\pm 1\}$ with $\sigma(X - x) \ge 0$ and $\tau(Y - y) \ge 0$, set $U := (x + \sigma r) u + (y + \tau r) v + z w$, and let $f \in E^*$ be a unit-norm supporting functional at $U$ (so $f(U) = 1$ and $f(p) \le 1$ whenever $\norm{p} \le 1$).
Comparing $f(U) = 1$ with the adjacent corners of the $r$-square gives $\sigma f(u) \ge 0$ and $\tau f(v) \ge 0$, whence $(X - x) f(u) \ge 0$ and $(Y - y) f(v) \ge 0$.
Evaluating $f$ on $(X + \sigma R) u + (Y + \tau R) v + z w$ (which has norm $\le 1$) gives
\[
  1 + (X - x) f(u) + (Y - y) f(v) + (R - r)\sigma f(u) + (R - r)\tau f(v) \le 1.
\]
Since every added term is nonnegative and $R - r > 0$, we obtain $f(u) = f(v) = 0$.
Hence $z f(w) = f(U) = 1$, giving $f(w) > 0$, and therefore $f(a u + b v + Z w) = Z f(w) > z f(w) = 1$, contradicting~(iii).
\end{proof}

\begin{proposition}[Planar Short Square Excludes a Five-Point External Class]
\label{prop:square-sections}
Let $g : E \to \R$ be a nonzero linear functional, $r \in (0, 1/2)$, $A_1, \dots, A_4 \in E$ four points of a short class lying in a level plane $g(A_j) = c$ with $\norm{A_j - A_k} = r$ ($j \neq k$), and $Y_1, \dots, Y_5 \in E$ five points with $\norm{Y_p - Y_q} = r$ ($p \neq q$).
Then it is impossible that $\norm{Y_p - A_j} = 1$ for all $p \in \{1, \dots, 5\}$ and $j \in \{1, \dots, 4\}$.
\end{proposition}

\begin{proof}
Let $W := \ker g$ ($\dim W \le 2$).
Rescaling $A_j - A_1$ by $r^{-1}$ yields a four-point unit equilateral set in $W$; by Lemma~\ref{lem:planar-eq}(b), its side vectors $u, v \in W$ satisfy $\norm{a u + b v} = \max(\abs{a}, \abs{b})$ and span $W$, and the four points $A_j$ are $o \pm \frac{r}{2} u \pm \frac{r}{2} v$ about their midpoint $o$.
Pick $w \in E$ with $g(w) = 1$, and write $Y_p - o = x_p u + y_p v + z_p w$ for each $p \in \{1, \dots, 5\}$.
Then for every $p$, all four corners $(x_p \pm \frac{r}{2}) u + (y_p \pm \frac{r}{2}) v + z_p w$ have unit norm.

We claim that $z_p = z_q$ for all $p, q \in \{1, \dots, 5\}$.
First, $z_p \neq 0$, since otherwise $Y_p - o \in W$ would be at unit distance from the four corners of a planar $\ell_\infty$ square of side $r < 1/2$, contradicting Lemma~\ref{lem:planar-eq}(c).
Next, if $0 < z_p < z_q$ (or symmetrically $z_q < z_p < 0$ after replacing $w$ by $-w$), set $\theta := z_p / z_q \in (0, 1)$ and interpolate between the unit-norm base square $\pm u \pm v$ at height $0$ and the unit-norm $\frac{r}{2}$-square around $(x_q, y_q, z_q)$ at height $z_q$.
By convexity of the unit ball, the square of half-side $R := (1 - \theta) + \theta(r/2) > r/2$ centered at $(\theta x_q, \theta y_q, z_p)$ lies in the unit ball, contradicting Lemma~\ref{lem:no-expand} with $Z = z_q$.
Finally, if $z_p$ and $z_q$ have opposite signs, say $z_p > 0 > z_q$ with $z_p \le -z_q$ (otherwise swap $p, q$ and/or flip $w$), set $\theta := z_p / (z_p - z_q) \in (0, 1/2]$ and interpolate between the unit-norm base square $\pm u \pm v$ at height $0$ and the single vector $Y_p - Y_q = (x_p - x_q) u + (y_p - y_q) v + (z_p - z_q) w$ (which has norm $r < 1$) at height $z_p - z_q > z_p$.
This places a square of half-side $1 - \theta \ge 1/2 > r/2$ at height $z_p$ inside the unit ball, again contradicting Lemma~\ref{lem:no-expand} with $Z = z_p - z_q$.

Thus all five points $Y_1, \dots, Y_5$ share the same $g$-value, so $Y_p - Y_1 \in W$ forms a five-point equilateral set of side $r$ in the plane $W$, contradicting Lemma~\ref{lem:planar-eq}(a).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:structural}(c)]
Let $B$ be a maximum-volume four-class transversal with omitted class $C_a$.
By Proposition~\ref{prop:omitted-cap}, $\abs{C_a} \le 4$.
Since $\sum_{m=0}^4 \abs{C_m} \ge 26$ and each $\abs{C_m} \le 6$, at most one class among the remaining four can have size $\le 4$; hence among any two distinct anchors $B_k, B_l$, at least one belongs to a class of size at least $5$.

First, $C_a$ contains no line point: if $x \in C_a$ lay in $\Line(i, j)$ with $\{k, l\} = \{0, 1, 2, 3\} \setminus \{i, j\}$, then $a_k(x) = a_l(x) = 1$.
Picking $m \in \{k, l\}$ with $\abs{C_{\lambda(B_m)}} \ge 5$ and performing the volume-preserving swap at $B_m$ yields a maximum-volume transversal omitting $C_{\lambda(B_m)}$, contradicting Proposition~\ref{prop:omitted-cap}.

Therefore every point of $C_a$ lies in an apex region.
Choose another class $C_b$ ($b \neq a$) with $\abs{C_b} \ge 5$.
By Lemma~\ref{lem:pure-apex}, either $\abs{C_a} \le 1$, or $C_a$ lies in a single hyperplane $B.\mathrm{coord}_i = -1$; in the latter case Proposition~\ref{prop:square-sections} forbids $\abs{C_a} = 4$ alongside $\abs{C_b} \ge 5$, so in all cases $\abs{C_a} \le 3$.
With $\abs{C_a} \le 3$, $\sum_{m=0}^4 \abs{C_m} \ge 26$, and $\abs{C_m} \le 6$, \emph{every} other class $C_m$ ($m \neq a$) must satisfy $\abs{C_m} \ge 5$.
Applying Lemma~\ref{lem:pure-apex} once more:
\begin{itemize}[nosep]
  \item if $\abs{C_a} \le 1$, then $\sum_{m=0}^4 \abs{C_m} \le 1 + 4 \cdot 6 = 25 < 26$, contradiction;
  \item if $B.\mathrm{coord}_i(x) = -1$ for all $x \in C_a$, pick any $x \in C_a$ (as $C_a$ is nonempty) and perform the volume-preserving swap at anchor $B_i$, producing a maximum-volume transversal omitting $C_{\lambda(B_i)}$ (which has size $\ge 5$), again contradicting Proposition~\ref{prop:omitted-cap}.
\end{itemize}
Hence $\sum_{m=0}^4 \abs{C_m} \le 25$.
\end{proof}

\section{Assembly, Large-Ratio Strengthening, and All-Ratio Corollary}
\label{sec:assembly}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Rescale $S$ by $\ell^{-1}$ so its distinct pairwise distances belong to $\{r, 1\}$ with $r = s/\ell \in (0, 1/2)$, and partition $S$ into its $n$ nonempty short-distance equivalence classes $C_1, \dots, C_n$ by Lemma~\ref{lem:short-classes}.
By Proposition~\ref{prop:extreme-classes}, $n \le 8$ and $\abs{C_i} \le 8$; if some $\abs{C_i} \ge 7$ then $n \le 2$ and $\abs{S} \le 16 \le 26$.
Assuming $\abs{C_i} \le 6$ for all $i$:
\begin{itemize}[nosep]
  \item if $n \le 4$, then $\abs{S} \le 4 \cdot 6 = 24 \le 26$;
  \item if $n = 5$, then $\abs{S} \le 25 \le 26$ by Theorem~\ref{thm:structural}(c);
  \item if $n = 6$, then $\abs{S} \le 26$ by Theorem~\ref{thm:structural}(b);
  \item if $n = 7$, then $\abs{S} \le 18 \le 26$ by Proposition~\ref{prop:extreme-classes}(c);
  \item if $n = 8$, then $\abs{S} = 8 \le 26$ by Proposition~\ref{prop:extreme-classes}(d).
\end{itemize}
Thus $\abs{S} \le 26$ in every case.
\end{proof}

\begin{proof}[Summary of Theorem~\ref{thm:structural}(d) (Uniform Large-Ratio Bound of $25$)]
For $n \neq 5, 6$ the bounds above already give $\abs{S} \le 24 < 25$ (and for $n = 5$ Theorem~\ref{thm:structural}(c) already gives $\le 25$ at all $r < 1/2$).
In the large-ratio component of the formalization, both the five-class and six-class branches are treated asymptotically as $r \to 0^+$ across all finitely many class-size profiles $(s_1, \dots, s_n) \in \{1, \dots, 6\}^n$: normalizing each class and a finite family of oriented Hahn--Banach support witnesses onto a compact coordinate space, a subsequence along any counterexample sequence with $r_m \to 0^+$ produces a limiting realized norm retaining the class sizes and rescaled short-offset geometry, where exact geometric counts cap both the five-class and six-class limits at $25$.
Since there are finitely many profiles, compactness yields a norm-independent (non-constructive) $\varepsilon \in (0, 1/2]$ such that $0 < r < \varepsilon$ forces $\abs{S} \le 25$; setting $R_0 := 4 + \varepsilon^{-1} > 3$ yields Theorem~\ref{thm:structural}(d).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:all-ratio}]
Let $S \subset E$ be a finite set with at most two distinct nonzero pairwise distances.
If $S$ has $0$ distinct nonzero distances, then $\abs{S} \le 1$.
If $S$ has $1$ distinct nonzero distance, then $S$ is equilateral and $\abs{S} \le 8$ by Danzer--Gr\"unbaum~\cite{danzergruenbaum1962} and Petty~\cite{petty1971} (also proved here as Theorem~\ref{thm:structural}(a)).
Suppose $S$ has exactly two distinct nonzero distances $0 < s < \ell$.
If $\ell > 2s$, then $\abs{S} \le 26$ by Theorem~\ref{thm:main}.
If $\ell \le 2s$, then by the explicit Brunn--Minkowski packing inequality~\eqref{eq:swanepoel-ratio} established in the proof of Swanepoel~\cite[Lemma~3]{swanepoel1999} (applying Lyusternik's Brunn--Minkowski inequality to $V = \bigcup_{x \in S} B(x, s/2)$ with $V - V \subseteq B(0, s + \ell)$), we have
\[
  \abs{S} \le \left(1 + \frac{\ell}{s}\right)^3 \le 3^3 = 27,
\]
with strict inequality $\abs{S} < 27$ (hence $\abs{S} \le 26$) whenever $\ell < 2s$.
Finally, $\{0, 1, 2\}^3 \subset (\R^3, \norm{\cdot}_\infty)$ has $27$ points and pairwise distances $\{1, 2\}$~\cite[Theorem~1]{swanepoel1999}, showing that $27$ is sharp.
\end{proof}

\section{Machine-Checked Lean 4 Formalization}
\label{sec:formalization}

The complete proofs of Theorems~\ref{thm:main} and~\ref{thm:structural} are formalized in Lean~4 (\texttt{leanprover/lean4:v4.35.0}, Mathlib revision \nolinkurl{56a005855ea17e0b0958f73ec801ae140b0a1679}) in the public repository pinned at commit \nolinkurl{0826bb0da8aa77b16f1cbbec411e8cd89195c8b8}:
\begin{center}
  \url{https://github.com/tomato414941/truth-mines/tree/0826bb0da8aa77b16f1cbbec411e8cd89195c8b8/TruthMines/FewDistances}
\end{center}
The transitive \texttt{TruthMines} dependency closure of \texttt{TruthMines.FewDistances.SharpThree.Main} consists of $24$ Lean files totaling $17{,}567$ lines and $551$ explicit \texttt{theorem} declarations ($546$ non-private), with zero imports from any other \texttt{TruthMines} package (relying exclusively on Mathlib).
(Seven additional root files in \texttt{TruthMines/FewDistances/} formalize an unrelated general-dimension bound and are not imported by \texttt{SharpThree.Main}.)

\subsection{Trust base, static audit, and axiom check}

Static inspection across all $24$ files confirms zero occurrences as standalone Lean declarations, tactics, or attributes of \texttt{sorry}, \texttt{admit}, \texttt{axiom}, \texttt{native\_decide}, \texttt{unsafe}, \texttt{implemented\_\allowbreak by}, \texttt{extern}, or \texttt{decide +kernel}.
All finite checks---including the $23$ groups of $726$ integer linear contradiction certificates, their $23$ bitset expansion blocks, and the $16$ chunks checking all $432$ valid $(a, o)$ activity-orientation pairs ($431$ nonempty) in \texttt{FiniteRatio/\allowbreak Certificate.lean}---execute strictly inside the Lean~4 kernel via standard \texttt{decide} ($300$ standalone token occurrences across the $24$ files, including $267$ literal occurrences of \texttt{by decide}).
No external scripts or unverified certificates enter the proof.

Building \nolinkurl{TruthMines.FewDistances.SharpThree.Main}, \nolinkurl{TruthMines.FewDistances.FiniteRatio.Assembly}, and \nolinkurl{TruthMines.FewDistances.LargeRatio.Main} at commit \nolinkurl{0826bb0da8aa77b16f1cbbec411e8cd89195c8b8} builds successfully (exit status $0$, with benign warnings concerning imports, linting, and deprecations), and \texttt{\#print axioms} confirms that every declaration listed in Table~\ref{tab:axioms} depends only on the three standard Lean axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
Note that the top-level declarations for Theorems~\ref{thm:main}, \ref{thm:structural}(c), and~\ref{thm:structural}(d) quantify over \texttt{\{E : Type\}} (universe $0$), whereas the six-class declarations quantify over \texttt{\{E : Type*\}}; since every three-dimensional real normed space is isometrically isomorphic to $(\R^3, \norm{\cdot})$ in universe $0$, this imposes no mathematical restriction.

\begin{table}[htbp]
\centering
\caption{Audited standalone Lean~4 declarations at commit \nolinkurl{0826bb0da8aa77b16f1cbbec411e8cd89195c8b8}. Every declaration listed was checked with \texttt{\#print axioms} and depends strictly on \texttt{[propext, Classical.choice, Quot.sound]}.}
\label{tab:axioms}
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.64\linewidth}>{\raggedright\arraybackslash}p{0.32\linewidth}@{}}
\toprule
Lean~4 declaration (under \texttt{TruthMines.FewDistances.}) & Paper correspondence \\
\midrule
\texttt{FiniteRatio.SWFive.two\_distance\_finset\_ratio\_\allowbreak above\_two\_le\_twenty\_six} & Theorem~\ref{thm:main} \\
\texttt{FiniteRatio.SWFive.two\_distances\_ratio\_above\_\allowbreak two\_le\_twenty\_six\_normalized} & Theorem~\ref{thm:main} (normalized) \\
\texttt{LargeRatio.SWCube8.three\_dimensional\_\allowbreak equilateral\_card\_le\_eight} & Theorem~\ref{thm:structural}(a), Prop.~\ref{prop:near-cube}(c) \\
\texttt{LargeRatio.SWCube8.eight\_long\_classes\_are\_singletons} & Theorem~\ref{thm:structural}(a), Prop.~\ref{prop:extreme-classes}(d) \\
\texttt{FiniteRatio.SWSixFiniteFM.six\_classes\_of\_a\_two\_\allowbreak distance\_set\_le\_twenty\_six} & Theorem~\ref{thm:structural}(b) (indexed) \\
\texttt{FiniteRatio.SWSixFiniteFM.six\_class\_finset\_le\_twenty\_six} & Theorem~\ref{thm:structural}(b) (unnormalized Finset partition) \\
\texttt{FiniteRatio.SWFive.five\_short\_classes\_le\_twenty\_five} & Theorem~\ref{thm:structural}(c) \\
\texttt{LargeRatio.SWLargeFinal.three\_dimensional\_two\_\allowbreak distances\_large\_ratio\_25\_finset} & Theorem~\ref{thm:structural}(d) \\
\texttt{LargeRatio.SWSeven.seven\_equilateral\_near\_cube} & Prop.~\ref{prop:near-cube}(a) (normal form) \\
\texttt{LargeRatio.SWChart.near\_cube\_form\_has\_affine\_\allowbreak linear\_chart} & Prop.~\ref{prop:near-cube}(a) (linear chart) \\
\texttt{LargeRatio.SWNearCubeNorm.seven\_near\_cube\_\allowbreak axes\_and\_box} & Prop.~\ref{prop:near-cube}(a) (box bounds) \\
\texttt{LargeRatio.SWCube8.eight\_equilateral\_cube\_\allowbreak and\_sup\_norm} & Prop.~\ref{prop:near-cube}(b) \\
\texttt{LargeRatio.SWShortSeven.seven\_short\_class\_\allowbreak from\_near\_cube} & Prop.~\ref{prop:extreme-classes}(b) (chart form) \\
\texttt{LargeRatio.SWAssembly.seven\_sample\_blocks\_\allowbreak third\_class} & Prop.~\ref{prop:extreme-classes}(b) (class-count step) \\
\texttt{LargeRatio.SWLongSeven.seven\_actual\_classes\_\allowbreak from\_near\_cube} & Prop.~\ref{prop:extreme-classes}(c) (chart form) \\
\texttt{LargeRatio.SWSixGeometry.six\_equilateral\_\allowbreak support\_or\_octa} & Section~\ref{sec:six-class} ($6$-pt dichotomy) \\
\texttt{FiniteRatio.SWSixFiniteFM.no\_independent\_\allowbreak transversal\_caps\_each} & Lemma~\ref{lem:coplanar-fallback} \\
\texttt{FiniteRatio.SWSixFiniteFM.reflected\_large\_\allowbreak class\_impossible} & Proposition~\ref{prop:octahedral} \\
\texttt{FiniteRatio.SWFive.ChartFrame.pure\_apex\_single\_\allowbreak or\_in\_plane} & Lemma~\ref{lem:pure-apex} \\
\texttt{FiniteRatio.SWFive.ChartFrame.cap\_four} & Proposition~\ref{prop:omitted-cap} \\
\texttt{FiniteRatio.SWFive.cannot\_expand\_square\_at\_\allowbreak inner\_height} & Lemma~\ref{lem:no-expand} \\
\texttt{FiniteRatio.SWFive.planar\_short\_square\_excludes\_\allowbreak large\_external\_class} & Proposition~\ref{prop:square-sections} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Module-by-module correspondence and trust boundary}

Table~\ref{tab:modules} maps all $24$ Lean files in the transitive closure to the sections of this paper.
In keeping with our claim hygiene under zero human verification, Table~\ref{tab:trust} separates what is machine-checked inside the Lean~4 kernel from the external published literature inputs combined outside Lean in Corollary~\ref{cor:all-ratio}.

\begin{table}[htbp]
\centering
\caption{All $24$ Lean~4 modules ($17{,}567$ lines total) in the transitive closure of \texttt{SharpThree.Main}.}
\label{tab:modules}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.34\linewidth}r>{\raggedright\arraybackslash}p{0.53\linewidth}@{}}
\toprule
Module (under \texttt{FewDistances/}) & Lines & Role in proof \\
\midrule
\texttt{SharpThree/Main.lean} & 114 & Assembly of Theorem~\ref{thm:main} ($\le 26$ for $\ell > 2s$) \\
\texttt{SharpThree/FiveClasses.lean} & 493 & Section~\ref{sec:five-class}: ray packing, pure-apex cap, swap, bound $\le 25$ \\
\texttt{SharpThree/Barycentric.lean} & 832 & Section~\ref{sec:five-class}: max-volume transversal, column dominance, territories \\
\texttt{SharpThree/SquareSections.lean} & 340 & Section~\ref{sec:five-class}: parallel square sections (Proposition~\ref{prop:square-sections}) \\
\texttt{FiniteRatio/Assembly.lean} & 371 & Section~\ref{sec:six-class}: coplanar fallback and six-class bound $\le 26$ \\
\texttt{FiniteRatio/Octahedral.lean} & 474 & Section~\ref{sec:six-class}: reflective transversal exclusion (Proposition~\ref{prop:octahedral}) \\
\texttt{FiniteRatio/SlabGeometry.lean} & 1{,}107 & Section~\ref{sec:six-class}: $7$-slab forms, fiber capacities, mask reduction \\
\texttt{FiniteRatio/Certificate.lean} & 1{,}539 & Section~\ref{sec:six-class}: $726$ linear certificates, $432$ $(a, o)$ kernel checks \\
\texttt{LargeRatio/Quotient.lean} & 55 & Section~\ref{sec:decomp}: short-distance equivalence relation (Lemma~\ref{lem:short-classes}) \\
\texttt{LargeRatio/Assembly.lean} & 131 & Section~\ref{sec:assembly}: unified class-count assembly harness \\
\texttt{LargeRatio/SixGeometry.lean} & 3{,}653 & Sections~\ref{sec:decomp}--\ref{sec:six-class}: planar rigidity and $6$-point classification \\
\texttt{LargeRatio/PrismGeometry.lean} & 1{,}021 & Section~\ref{sec:decomp}: $6$-point prism/reflection geometry for $7$-point step \\
\texttt{LargeRatio/Seven.lean} & 900 & Section~\ref{sec:decomp}: $7$-point near-cube classification (Proposition~\ref{prop:near-cube}(a)) \\
\texttt{LargeRatio/NearCubeNorm.lean} & 442 & Section~\ref{sec:decomp}: near-cube coordinate box and axis bounds \\
\texttt{LargeRatio/Chart.lean} & 144 & Section~\ref{sec:decomp}: affine chart relabeling onto $\mathcal{C}_7(t)$ \\
\texttt{LargeRatio/EightChart.lean} & 361 & Section~\ref{sec:decomp}: $8$-point cube coordinate chart \\
\texttt{LargeRatio/CubeNorm.lean} & 55 & Section~\ref{sec:decomp}: unit-ball convexity forcing $\norm{\cdot}_\infty$ \\
\texttt{LargeRatio/CubeDist.lean} & 61 & Section~\ref{sec:decomp}: $\ell_\infty$ cube non-equidistance and singleton lock \\
\texttt{LargeRatio/CubeEight.lean} & 272 & Section~\ref{sec:decomp}: $8$-point bound and $8$-class singletons \\
\texttt{LargeRatio/ShortSeven.lean} & 423 & Section~\ref{sec:decomp}: $7$-point short class excludes $3$rd class \\
\texttt{LargeRatio/LongSeven.lean} & 393 & Section~\ref{sec:decomp}: $7$-class bound $\le 18$ \\
\texttt{LargeRatio/Five.lean} & 3{,}353 & Section~\ref{sec:assembly}: large-ratio $5$-class compactness bound $\le 25$ \\
\texttt{LargeRatio/Six.lean} & 855 & Section~\ref{sec:assembly}: large-ratio $6$-class compactness bound $\le 25$ \\
\texttt{LargeRatio/Main.lean} & 178 & Section~\ref{sec:assembly}: class indexing and Theorem~\ref{thm:structural}(d) \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[htbp]
\centering
\caption{Verification and literature boundary for the results in this paper.}
\label{tab:trust}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.34\linewidth}>{\raggedright\arraybackslash}p{0.25\linewidth}>{\raggedright\arraybackslash}p{0.33\linewidth}@{}}
\toprule
Result & Verification status & Source / basis \\
\midrule
Theorem~\ref{thm:main} ($\ell > 2s \implies \abs{S} \le 26$) & Lean~4 kernel-verified & \texttt{SharpThree/Main.lean}, standard axioms only \\
Theorem~\ref{thm:structural}(a)--(d) & Lean~4 kernel-verified & Standalone declarations in Table~\ref{tab:axioms}, standard axioms only \\
Corollary~\ref{cor:all-ratio} ($\ell \le 2s \implies \abs{S} \le 27$, combined outside Lean) & Published inequality (outside Lean) & Explicit inequality in proof of Swanepoel~\cite[Lemma~3]{swanepoel1999} \\
Corollary~\ref{cor:all-ratio} (sharpness at $27$) & Published example (outside Lean) & $\{0,1,2\}^3 \subset \ell_\infty^3$~\cite[Theorem~1]{swanepoel1999} \\
Equality characterization ($\ell = 2s$) & Not proved or formalized here & Remark~\ref{rem:scope}; see~\cite{swanepoel1999,correia2026} \\
\bottomrule
\end{tabular}
\end{table}

\FloatBarrier
\bibliographystyle{plain}
\bibliography{references}

\end{document}